\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{booktabs,array,enumitem,microtype,mathrsfs,float,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Multichromatic numbers on Cayley expanders}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Preserving All Multichromatic Numbers on Cayley Expanders of Logarithmic Girth},
  pdfkeywords={Multicoloring, Cayley graphs, graph homomorphisms, girth, expanders}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\FF}{\mathbb F}
\newcommand{\one}{\mathbf 1}
\DeclareMathOperator{\KG}{KG}
\DeclareMathOperator{\girth}{girth}
\DeclareMathOperator{\PSL}{PSL}
\DeclareMathOperator{\Cay}{Cay}
\setlist{itemsep=2pt,topsep=4pt}

\allowdisplaybreaks[2]
\begin{document}
\title{Preserving All Multichromatic Numbers on\\Cayley Expanders of Logarithmic Girth}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle

\begin{abstract}
For any finite nonbipartite graph $X$ we construct arbitrarily large
connected Cayley graphs of fixed degree, logarithmic girth and a
uniform two-sided spectral gap. Each graph has the same $b$-fold
chromatic number as $X$ for every $b\ge1$. For a connected base we
also construct regular expanders mapping onto it and preserving all
vertex demands and lists pulled back along the map. When the base is
vertex-transitive these expanders can be Cayley graphs, and pullback
gives a bijection on colorings attaining the fractional bound.
We prove a local rounding theorem independent of the palette size
and translate blocks of Ramanujan generators to avoid short relations.
As an application we characterize which multiplicities can attain a
prescribed rational fractional chromatic number greater than two at
a fixed ordinary chromatic number. We realize both extremal sequences
and count their tight colorings.
\end{abstract}

\noindent\textbf{Keywords.} Multicoloring, Cayley graph, graph homomorphism, girth, expander, Kneser graph.

\section{The simultaneous coloring problem}\label{sec:intro}

In a $b$-fold coloring each vertex receives a set of $b$ colors, and
adjacent vertices receive disjoint sets. Write $\chi_b(X)$ for the
fewest colors needed. The ordinary chromatic number is $\chi_1(X)$.
Knowing $\chi_1(X)$ and the fractional chromatic number can still
leave many values of $\chi_b(X)$ undetermined. Can we preserve the
\emph{entire sequence} while excluding all short cycles, even if the
new graphs must be symmetric and expand uniformly?

For example, there is a family of Cayley expanders in which
\[
 \chi_b=3b+1 \quad\text{if } b\in\{1,2,3,5,6,9,10,13,17\},
 \qquad \chi_b=3b \quad\text{otherwise}.
\]
Every member has exactly this set of exceptions, however large its girth.
Section~\ref{sec:prescribe} gives the construction behind the example.

All graphs are finite, undirected and simple unless a multigraph is
specified. We use natural logarithms. For a regular graph $Y$ of positive
degree let $T_Y$ be its normalized adjacency operator and let $\one$
denote the constant function one. A bound on
$\|T_Y|_{\one^\perp}\|$ controls both ends of the nontrivial spectrum.

\begin{theorem}[Simultaneous preservation]\label{thm:main}
For every nonbipartite graph $X$ there are a finite group $A$, an integer
$D>0$, and constants $\eta,\kappa>0$ with the following property.
For infinitely many primes $\ell$ there is a connected $D$-regular
Cayley graph $Y_\ell$ on $A\times\PSL_2(\FF_\ell)$ such that
\begin{equation}\label{eq:main}
 \girth(Y_\ell)\ge\kappa\log |V(Y_\ell)|,\qquad
 \|T_{Y_\ell}|_{\one^\perp}\|\le1-\eta,\qquad
 \chi_b(Y_\ell)=\chi_b(X)\quad(b\ge1).
\end{equation}
The same graph works for all $b$.
\end{theorem}

A bipartite graph with an edge has $\chi_1=2$. A connected regular
graph of positive degree with this chromatic number has eigenvalue $-1$
for normalized adjacency. An edgeless graph has $\chi_1\le1$. Thus
the hypothesis on $X$ is necessary for~\eqref{eq:main}.

\subsection{Demands, lists and equality}

Write $\chi(X;\mathbf b)$ for the minimum palette size with
$b_i\in\Z_{\ge0}$ colors required at vertex $i$. With lists $L_i$ we
also require these colors to belong to $L_i$. All palettes and lists
are finite. A color class is the independent set of vertices using
that color. Different colors may have the same class. Feasibility
allows surplus colors, which can be trimmed at each vertex. When
counting colorings we require exactly the stated demands and count
only used colors.
For real demands $\mathbf b\ge0$ define
\[
 \chi_f(X;\mathbf b)=
 \min\left\{\sum_I w_I : w_I\ge0,\ 
                  \sum_{I\ni i}w_I\ge b_i\ \text{for all }i\right\},
\]
where $I$ ranges over independent sets. Put $\chi_f(X)=\chi_f(X;\one)$.
Clearing denominators in a rational optimum and scaling integral
colorings back shows that
$\chi_f(X)=\min_{b\ge1}\chi_b(X)/b$ for nonempty $X$.
Call a $b$-fold coloring \emph{tight} if it uses $b\chi_f(X)$ colors.

A homomorphism $\pi:Y\to X$ sends edges to edges. It pulls back demands
and lists by assigning to each $y$ the data at $\pi(y)$. Pullback of a
coloring gives one direction of the following assertions immediately.

\begin{theorem}[Preservation over a base graph]\label{thm:over}
For every connected nonbipartite graph $X$ there are connected regular
graphs $Y$ of arbitrarily large order, of one fixed degree and with
uniform girth and spectral bounds as in~\eqref{eq:main}, admitting surjective
homomorphisms $\pi:Y\to X$ such that
\begin{align}
 \chi(Y;\pi^*\mathbf b)&=\chi(X;\mathbf b)
       &&(\mathbf b\in\Z_{\ge0}^{V(X)}),\label{eq:int}\\
 \chi_f(Y;\pi^*\mathbf b)&=\chi_f(X;\mathbf b)
       &&(\mathbf b\in\R_{\ge0}^{V(X)}).\label{eq:frac}
\end{align}
For every nonnegative integer demand vector and every system of
lists on $X$, feasibility is equivalent to feasibility for the
pulled-back data on $Y$. Moreover, if each vertex of $X$ has a
strictly positive weight and this weight is split equally among its
preimages, pullback gives a bijection on maximum-weight independent sets.

If $X$ is also vertex-transitive, the graphs can be the Cayley graphs of
Theorem~\ref{thm:main}, with equal fiber sizes. Pullback then gives
bijections on maximum independent sets and, at each $b$, on tight
colorings with a fixed palette.
\end{theorem}

The list assertion concerns lists constant on each fiber. It does
not assert equality of the ordinary list chromatic numbers. The
distinction between retaining costs and retaining individual colorings
matters even for a triangle with a pendant vertex
(Example~\ref{ex:leaf}). For an arbitrary
nonbipartite $X$, the Cayley construction in Theorem~\ref{thm:main}
goes through a vertex-transitive graph with the same sequence. It does
not require a map from the Cayley graph onto the original $X$.

\subsection{Relation to earlier work}

Let $\KG(n,k)$ be the graph of $k$-subsets of $[n]=\{1,\ldots,n\}$
with disjointness as adjacency, for $n\ge k\ge1$. The homomorphism
formulation of multicoloring \cite{stahl83,vhx84} is
\[
                   X\longrightarrow\KG(n,k)
                   \quad\Longleftrightarrow\quad \chi_k(X)\le n .
\]
Sparse incomparability gives high-girth graphs preserving homomorphism
tests to targets of any fixed bounded order. See Ne\v{s}et\v{r}il and
Zhu \cite{nz84} and the expander construction of Kun \cite{kun}.
Here the targets are restricted to Kneser graphs, but their orders are
unbounded. Kun's criterion \cite[Lemma~13]{kun} depends on the size
of the target. Our local hypothesis~\eqref{eq:norm} depends only on
the maximum degree of the base. Lemma~\ref{lem:prod} supplies a finite
list of colorings that generates all upper bounds for $X$. These upper
bounds alone do not exclude a cheaper coloring on the new graph.

Section~\ref{sec:round} proves the reverse inequality by recovering
a coloring on the base from any coloring of the larger graph. We obtain the required local expansion from the
Ramanujan graphs of Lubotzky, Phillips and Sarnak \cite{lps84,an84}.
Random Cayley girth arguments already use word estimates and a union
bound \cite{random}. Short words with constants are also studied in the
theory of mixed identities \cite{mixed}. Our generating sets occur in
blocks. Each block must have a prescribed averaging operator up to two
translations, while the union must satisfy a single girth bound.
Section~\ref{sec:word} proves the needed simultaneous estimate.
Section~\ref{sec:lift} constructs the graphs and Section~\ref{sec:prescribe}
applies the result to equality in the fractional bound.

\section{Recovering colors on the base graph}\label{sec:round}

Let $\pi:H\to G$ be a surjective homomorphism onto a nonempty graph with fibers $V_i$
of the same size $N$. Use the uniform probability measure on each
fiber. Put $d=\max\{1,\Delta(G)\}$. For each edge $iu$ of $G$ suppose
there is a nonnegative doubly stochastic matrix $P_{iu}$, with rows in
$V_i$ and columns in $V_u$, supported on edges of $H$. Its transpose
can be used in the reverse direction. Suppose
\begin{equation}\label{eq:norm}
  \|P_{iu}v\|_2\le\epsilon\|v\|_2\quad(v\perp\one),\qquad
                  \epsilon\le \frac{1}{3d^{3/2}} .
\end{equation}
This is a singular value condition. The matrix may ignore some edges.

\begin{lemma}[Densities of one independent set]\label{lem:charge}
Let $x_i=|I\cap V_i|/N$ for an independent set $I$ of $H$. Set
$\delta=1/(2d)$. Then $A=\{i:x_i\ge\delta\}$ is independent in $G$.
Along each edge $iu$,
\begin{equation}\label{eq:charge}
                u\in A\quad\Longrightarrow\quad 4d^2 x_i\le1-x_u .
\end{equation}
\end{lemma}
\begin{proof}
Write $x=x_i$, $y=x_u$. The two indicators $f,g$ have
$\langle f,P_{iu}g\rangle=0$. Subtract their means and apply
\eqref{eq:norm} to get $xy\le\epsilon\sqrt{x(1-x)y(1-y)}$. Hence
\[
                        xy\le\epsilon^2(1-x)(1-y),
\]
also when $xy=0$. Since $\epsilon<\delta$, both densities cannot
reach $\delta$. If $y\ge\delta$, then
$x\le(\epsilon^2/\delta)(1-y)\le(1-y)/(4d^2)$.
\end{proof}

Using only the high-density sets of the colors can miss a request:
many small fractions of colors may add up to one or more units on a
fiber. We will insert some of these colors. Inequality~\eqref{eq:charge}
makes each possible conflict inexpensive on average.

\begin{theorem}[Greedy recovery]\label{thm:round}
Assume~\eqref{eq:norm}. Assign each vertex of $H$ a set of colors,
with disjoint sets at adjacent vertices. Suppose that on $V_i$ the
\emph{average} number of colors per vertex is at least a
prescribed nonnegative integer $b_i$, for each $i$. Then $G$ admits a coloring with exactly
$b_i$ colors at $i$, using there only colors that occurred somewhere
in $V_i$. In particular~\eqref{eq:int} and the list assertion of
Theorem~\ref{thm:over} hold for $\pi$.
\end{theorem}
\begin{proof}
Index the colors by $k$. Let $f_{ki}$ be the fraction of $V_i$ using
color $k$, and put $A_k=\{i:f_{ki}\ge\delta\}$. These are independent
sets by Lemma~\ref{lem:charge}. Compute the following quantities once,
before making any changes:
\[
 M_i=|\{k:i\in A_k\}|,\qquad
 D_i=\sum_{k:i\in A_k}(1-f_{ki}),\qquad
 Z_i=\sum_{k:i\notin A_k} f_{ki}.
\]
The average on $V_i$ gives $b_i\le\sum_k f_{ki}=M_i-D_i+Z_i$. Reserve up to $\lfloor D_i\rfloor$
deletions at $i$ and request
\begin{equation}\label{eq:request}
                  R_i=\max\{0,b_i-M_i+\lfloor D_i\rfloor\}\le \lfloor Z_i\rfloor
\end{equation}
insertions. Meeting these requests within the deletion allowances
suffices.

\smallskip\noindent\emph{Choosing the colors.}
Process the vertices in nondecreasing order of $R_i$, breaking ties
arbitrarily. Skip vertices with $R_i=0$. At $i$ consider the colors
$k$ with $0<f_{ki}<\delta$. Discard a color if an earlier neighbor
has selected it for insertion. Since each such neighbor has selected at
most $R_i$ colors, the remaining set $K_i$ satisfies
\begin{equation}\label{eq:remaining}
             \sum_{k\in K_i} f_{ki}\ge Z_i-dR_i\delta\ge R_i/2.
\end{equation}
Assign to a remaining color the price
\[
                      w_{ki}=\sum_{u\in N_G(i)\cap A_k}\frac{1}{D_u}.
\]
Every denominator used here is positive by~\eqref{eq:charge}, since
$f_{ki}>0$. For any neighbor $u$, summing~\eqref{eq:charge} over colors
with $u\in A_k$ gives $\sum_{k:u\in A_k} f_{ki}\le D_u/(4d^2)$.
It follows that
\begin{equation}\label{eq:price}
 \sum_{k\in K_i}2f_{ki}w_{ki}
 \le\sum_{\substack{u\in N_G(i)\\D_u>0}}
         \frac{2}{D_u}\frac{D_u}{4d^2}\le\frac{1}{2d}.
\end{equation}
Select the $R_i$ cheapest distinct remaining colors. Their total price
is at most $1/(2d)$. Indeed the weights $2f_{ki}$ lie in $[0,1]$
and have sum at least $R_i$ by~\eqref{eq:remaining}. Trimming to this
integer total and moving weight toward cheaper entries can only lower
the cost. In particular there are enough distinct colors.

\smallskip\noindent\emph{Performing the changes.}
For each $k$, let $B_k$ consist of the vertices that selected it.
The exclusion rule makes $B_k$ independent. Use the independent set
\[
               B_k\ \cup\ \bigl(A_k\setminus N_G(B_k)\bigr)
\]
as the new color class, where $N_G(B_k)$ is the union of the neighborhoods
of its members. If $D_u>0$, a neighbor $i$ can cause at most $D_u/(2d)$
deletions at $u$, since each costs $1/D_u$ in~\eqref{eq:price}.
Even counting repeated deletions, the total at $u$ is at most $D_u/2$.
If $D_u=0$, no deletion is possible. Thus the integer loss is at most
$\lfloor D_u\rfloor$. There are at least
$M_u-\lfloor D_u\rfloor+R_u\ge b_u$ colors left at $u$, because each
insertion lies outside its original class. Trim to $b_u$.
Every retained or inserted color occurred on the corresponding fiber.
Thus lists pulled back from $G$ are respected. A pointwise demand
implies its average version, and a coloring of $G$ pulls back to $H$,
giving the two assertions.

\end{proof}

\begin{proposition}[Projecting independent sets]\label{prop:rigid}
Under~\eqref{eq:norm}, let $I$ be independent in $H$ and write
$n_i=|I\cap V_i|$. There are $N$ independent sets $J_1,\ldots,J_N$
of $G$, allowing repetitions and empty sets, such that
\begin{equation}\label{eq:dom}
                   \sum_{j=1}^N \one_{J_j}(i)\ge n_i
                   \qquad(i\in V(G)).
\end{equation}
If $I$ is not a union of whole fibers, at least one inequality can
be made strict. Consequently~\eqref{eq:frac} and the assertion about
positive weights in Theorem~\ref{thm:over} hold for $\pi$.
\end{proposition}
\begin{proof}
Start with $N$ labels. Call $i$ high if $n_i/N\ge\delta$, and low
otherwise. Give each low vertex $n_i$ distinct labels avoiding those
already given to its low neighbors, in any vertex order. The total
request of a low vertex and its low neighbors is less than
$(d+1)\delta N\le N$. Hence this is possible. Give each high vertex
$u$ every label unused by its neighbors. The high vertices are
independent. By~\eqref{eq:charge} the neighbors of $u$ forbid at most
$(N-n_u)/(4d)$ labels. Thus $u$ receives at least $n_u$ labels,
strictly more if $n_u<N$. If all high fibers are full, a low vertex
with $0<n_i<N$ has no high neighbor by~\eqref{eq:charge}, and can
take one additional label by the strict bound for low neighborhoods.
The label classes give~\eqref{eq:dom}.

In a fractional coloring of $H$, replace weight $w_I$ by weight
$w_I/N$ on each of the $J_j$ for $I$. At $i$ this gives at least
the average coverage over $V_i$, with unchanged total weight.
Conversely, independent sets of $G$ pull back. This proves
\eqref{eq:frac} directly for real demands.

For weights $a_i>0$, the average weight of the $J_j$ is at least
$\sum_i a_i n_i/N$, the weight of $I$ upstairs, and is strictly
larger if $I$ meets some fiber in a nonempty proper subset and we
choose the strict version of~\eqref{eq:dom}. Pullback
preserves weight. Hence a maximum-weight set upstairs must be a union
of fibers, and the corresponding vertices form an independent set
since each base edge has an edge above it. Surjectivity gives uniqueness.
\end{proof}

\begin{corollary}\label{cor:tight}
If in addition $G$ is vertex-transitive, every tight $b$-fold coloring
of $H$ is the pullback of a unique such coloring of $G$ on the same
palette.
\end{corollary}
\begin{proof}
Let $\alpha$ denote the independence number. Counting incidences
gives $\chi_f(G)\ge |V(G)|/\alpha(G)$. Averaging a maximum
independent set over the automorphism group and scaling the resulting
uniform coverage gives equality. Proposition~\ref{prop:rigid} with
unit base weights gives $\alpha(H)=N\alpha(G)$, so
$\chi_f(H)=\chi_f(G)=|V(H)|/\alpha(H)$. A tight coloring has
$b|V(H)|$ incidences with $b\chi_f(H)$ classes, each of size at most
$\alpha(H)$. Every class is therefore maximum. Apply the proposition
to each class. Surjectivity gives uniqueness.
\end{proof}

\begin{example}[Inserting a color and resolving a conflict]\label{ex:insert}
Take a triangle as the base. Use copies of $\FF_2^7\setminus\{0\}$
as its three fibers, joining $x$ to $y$ across each pair when
$x\cdot y=1$. The bipartite adjacency matrix $B$ has row and column
sums $64$. Distinct rows have inner product $32$, so
$BB^{\mathsf T}=32(I+J)$ with $J$ the all-ones matrix.
The squared centered norm of $B/64$ is $1/128$, below the squared bound
$1/72$ in~\eqref{eq:norm} for $d=2$.

Index $127$ colors by the nonzero vectors $x$. Give color $x$ to
vertex $x$ in the first fiber and to every $y$ with $x\cdot y=0$
in the second. Leave the third fiber empty. For each color the
densities are $(1,63,0)/127$, and the demands are $(1,63,0)$.
At threshold $1/4$ all initial color classes consist of the second
base vertex alone. Thus $D_2=64$, $R_1=1$, and $R_2=R_3=0$.
Selecting any one color at the first vertex costs $1/64$. Removing
it at the second vertex leaves $126$ colors there, of which $63$
suffice.
\end{example}

\section{Translations avoiding short relations}\label{sec:word}

An average of right translations by $UsV$ has the same singular values
as the average for $s$, since the two extra translations are unitary.
For the girth we need to exclude relations involving several such blocks
at once. We give a finite-field argument using a single random scalar
shared by all translations.

\begin{lemma}\label{lem:translate}
Let $r,s_0$ be fixed positive integers. For arbitrarily large odd
primes $\ell$ let $S\subset\Gamma_\ell=\PSL_2(\FF_\ell)$ be a symmetric
set of size $s_0$, excluding the identity, whose simple Cayley graph
has girth at least $\gamma\log\ell$ for some fixed $\gamma>0$.
For each sufficiently large such prime one can choose $U_i,V_i\in
\Gamma_\ell$, $1\le i\le r$, so that the formal generators
\[
                         g_{i,s}=U_i s V_i,\qquad s\in S,
\]
satisfy no nonempty freely reduced relation of length less than
$\gamma'\log\ell$, where
\[
             \gamma'=\min\left\{\gamma/2,\frac{1}{4\log(2rs_0)}\right\}.
\]
A freely reduced word contains no adjacent letter and its formal
inverse. A cyclically reduced word also has this property across
its ends. Each $(i,s)$ has a separate formal inverse, even if
$s=s^{-1}$ in the group.
\end{lemma}

\begin{proof}
It suffices to exclude cyclically reduced words, since stripping inverse
ends of a nonempty freely reduced word gives a nonempty cyclically
reduced word representing a conjugate. Fix such a cyclic word of length
$k<\gamma'\log\ell$. Choose a determinant-one matrix for each $s$.
Use its matrix inverse for $s^{-1}$ in the expansion of $g_{i,s}^{-1}$.
Signs of lifts do not affect the projective identity test.

\smallskip\noindent\emph{Which constants survive?}
Expand each positive and negative letter, respectively, as
\[
                         U_i s V_i,\qquad V_i^{-1}s^{-1}U_i^{-1}.
\]
At a boundary, inverse variables cancel precisely when the indices
agree and the signs are opposite. Every resulting nonempty string of
constants is a walk in the Cayley graph of $S$ without immediate
backtracking. For instance, $s t^{-1}$ from a positive letter followed
by a negative one would backtrack only for $s=t$, an excluded formal
cancellation. The same applies in the opposite order. A closed
nonbacktracking walk contains a cycle of at most its length, so each
such string of length at most $k$ has nonscalar product. If all
variables disappear, the constants form a single circular string
and the relation is impossible. A trace test alone would not justify
this step: a nonidentity unipotent matrix can have trace two.

Otherwise write the cyclic expression, up to rotation, as
\[
             W_1^{\sigma_1}C_1\cdots W_h^{\sigma_h}C_h,
      \qquad 1\le h\le2k,\qquad \sigma_j\in\{+1,-1\}.
\]
Each $W_j$ is one of the $2r$ variable names. Each $C_j$ is either
a nonscalar product of constants or the identity. An identity gap
comes only from an original boundary that did not cancel, so the
variables on either side are not formal inverses.

\smallskip\noindent\emph{A random choice preserving the block structure.}
For each variable name $W$ choose independently a uniform ordered
basis $P_W$ of $\FF_\ell^2$. Use one independent uniform
$t\in\FF_\ell^\times$ for all the names, and set
\[
                   W=P_W\operatorname{diag}(t,t^{-1})P_W^{-1}.
\]
We use the same matrix each time the name occurs. Denote the two
columns of $P_W$ by $v_{W,+},v_{W,-}$, their lines by $L_{W,+},L_{W,-}$ and
the dual rows by $\alpha_{W,+},\alpha_{W,-}$. As a Laurent polynomial
in $t$, the trace has coefficient of $t^h$ equal to
\begin{equation}\label{eq:leading}
            \prod_{j=1}^h
            \alpha_{W_j,\sigma_j} C_j v_{W_{j+1},\sigma_{j+1}},
\end{equation}
with cyclic subscripts. Indeed the leading matrix of each variable
letter is the rank-one projection onto its indicated column along
the other column.

A factor vanishes exactly when $C_j L_{W_{j+1},\sigma_{j+1}}
=L_{W_j,-\sigma_j}$. For different names the probability is
$1/(\ell+1)$. For the same name and equal signs the other line,
conditional on the first, is uniform among $\ell$ choices, so the
probability is at most $1/\ell$. For the same name and opposite signs
the intervening matrix is nonscalar and fixes at most two projective
lines. The probability is at most $2/(\ell+1)$. Even if a factor
occurs repeatedly, the union bound gives probability at most
$2h/(\ell+1)$ that~\eqref{eq:leading} vanishes.

If the coefficient is nonzero, writing $\tau(t)$ for the trace gives
a nonzero polynomial $t^{2h}(\tau(t)^2-4)$ of degree $4h$.
A projective identity requires its vanishing. The converse need not
hold. Conditioning first on the bases, we obtain a failure probability
for this word of at most
\[
               \frac{2h}{\ell+1}+\frac{4h}{\ell-1}
                     \le\frac{12k}{\ell-1}.
\]
There are at most $(2rs_0)^k$ words of length $k$. The sum of the
failure bounds for $1\le k<\gamma'\log\ell$ is
$O(\ell^{-3/4}\log\ell)$, since
$(2rs_0)^{\gamma'\log\ell}\le\ell^{1/4}$. Thus a single choice of
all translations works simultaneously.
\end{proof}

\section{Construction of the expanders}\label{sec:lift}

\subsection{A finite transitive graph for the whole sequence}

For graphs $G_j$, their direct product has tuples as vertices and
requires adjacency in every coordinate. The following reduction only
uses colorings of finite graphs.

\begin{lemma}\label{lem:prod}
For each nonbipartite graph $X$ there is a connected vertex-transitive
nonbipartite graph $P$ with $X\to P$ and $\chi_b(P)=\chi_b(X)$ for all
$b\ge1$. We may take $P$ to be a finite direct product of Kneser graphs.
\end{lemma}
\begin{proof}
Let the columns of $B$ be the incidence vectors of the nonempty
independent sets of $X$. A vector of multiplicities $z$ specifies how
many colors have each class. Consider all nonnegative integer solutions $(z,b)$ of
$Bz=b\one$. The nonzero solutions minimal in coordinatewise order form
a finite set by Dickson's lemma. Indeed an infinite sequence of
nonnegative integers has an infinite constant or strictly increasing
subsequence. Apply this one coordinate at a time to obtain two
comparable vectors in any infinite sequence of distinct solutions. Subtracting a minimal nonzero solution below
a given one and inducting on the coordinate sum proves finite generation.

Every nonzero solution has $b>0$. For each minimal one record the pair
$(a,c)=(b,\sum_I z_I)$. This gives a coloring with $a$ colors at each
vertex and $c$ colors in total. Counting on an odd cycle of length
$2t+1$ yields $ct\ge a(2t+1)$, so $c>2a$. Take the product $P$ of
$\KG(c,a)$ over these pairs. The recorded colorings give $X\to P$.
Conversely, an optimal $b$-fold coloring of $X$ gives a solution of
$Bz=b\one$ with $\sum_I z_I=\chi_b(X)$. Decompose it into minimal
solutions. For each positive-demand summand, take the coloring of $P$
given by the corresponding projection, with fresh colors each time.
This uses $\chi_b(X)$ colors, so $\chi_b(P)\le\chi_b(X)$.
The map $X\to P$ gives the opposite inequality.

Each factor is vertex-transitive and connected: two $a$-sets differing
by a single exchange have a common disjoint $a$-set since $c\ge2a+1$.
The map from $X$ forces each factor to be nonbipartite. In a connected
nonbipartite graph any two vertices admit walks of every sufficiently
large length, by taking an odd detour and padding by two-step walks.
Synchronize the lengths in all coordinates to obtain connectivity.
The product action is transitive and $X\to P$ precludes bipartiteness.
\end{proof}

\subsection{Choice of the small singular value}

Fix any desired $\epsilon>0$. Choose a prime $p\equiv1\pmod4$ with
$2\sqrt p/(p+1)<\epsilon$. Use sufficiently large primes
$\ell\equiv1\pmod{4p}$. Dirichlet's theorem supplies infinitely many
choices, and quadratic reciprocity makes $p$ a square modulo $\ell$.
The nonbipartite Lubotzky--Phillips--Sarnak construction
\cite{lps84} gives a symmetric set $S$ of $p+1$ elements in
$\Gamma_\ell=\PSL_2(\FF_\ell)$, excluding the identity, such that
\begin{equation}\label{eq:lps}
 \girth(\Cay(\Gamma_\ell,S))\ge\gamma\log\ell,\qquad
 \|T_S|_{\one^\perp}\|\le 2\sqrt p/(p+1)<\epsilon .
\end{equation}
For example, $\gamma=2/\log p$ works by
\cite[Theorem~4.2.2(a)]{book} for $\ell>2\sqrt p$.
A weaker bound in \cite[Theorem~3.1]{an84} also suffices. We use right multiplication for edges,
so $R_g f(x)=f(xg)$ and $T_S=|S|^{-1}\sum_{s\in S}R_s$.
Each $R_U T_S R_V$ is doubly stochastic with the same norm as $T_S$
on centered functions.

\subsection{The Cayley case}

\begin{proof}[Proof of Theorem~\ref{thm:main} and the transitive case of Theorem~\ref{thm:over}]
Use $P=X$ when $X$ is connected and vertex-transitive. In all other
cases take $P$ from Lemma~\ref{lem:prod}. Let $A$ be a transitive
subgroup of $\operatorname{Aut}(P)$ and fix $v\in V(P)$. Set
\[
               B=\{a\in A:v\sim av\},\qquad Z=\Cay(A,B).
\]
This is the Cayley multiple of a vertex-transitive graph due to
Sabidussi~\cite{sab}. The set $B$ is symmetric and excludes the
identity. Since $x^{-1}y\in B$ exactly when $xv\sim yv$, under the map
$a\mapsto av$, each vertex of $P$ has the same number of
independent twins in $Z$, with complete bipartite edges between
adjacent classes. The map has a homomorphic section obtained by choosing one
twin per vertex. Thus demands and lists pulled back to $Z$ have the
same feasibility and costs as on $P$. Every maximum independent set of
$Z$ uses all twins of every vertex it meets, so these sets correspond
bijectively as well. The graph $Z$ is connected and nonbipartite.
Write $\theta=\|T_Z|_{\one^\perp}\|<1$.

Take $d=|B|$ and $\epsilon=1/(3d^{3/2})$ in~\eqref{eq:lps}.
Choose translations by Lemma~\ref{lem:translate} indexed by $a\in B$.
On $A\times\Gamma_\ell$ take the Cayley graph with generators
\begin{equation}\label{eq:gen}
                         (a,U_a s V_a)\quad(a\in B,\ s\in S)
\end{equation}
and their inverses. Take $\ell$ large enough that $\gamma'\log\ell>2$.
The absence of relations of lengths one and two
in the second coordinate gives a simple graph of degree
$D=2|B|(p+1)$, including when $a=a^{-1}$. Any simple cycle gives a
cyclically reduced relation in that coordinate. Thus the girth is at
least $\gamma'\log\ell$. Since $|\Gamma_\ell|=\ell(\ell^2-1)/2$,
we can take $\kappa=\gamma'/4$ for sufficiently large $\ell$.

On functions constant on each fiber over $A$, the normalized adjacency
acts as $T_Z$, since the inverse half of the generators induces the
same average. On the orthogonal complement every fiber has mean zero.
For fixed $a$ the forward average permutes fibers and applies
$R_{U_a}T_S R_{V_a}$ within them. Its norm there is at most $\epsilon$,
and the same holds for its adjoint. Averaging shows that the norm off
global constants is at most $\max\{\theta,\epsilon\}<1$. This also
proves connectivity, since a disconnected regular graph has a
nonconstant eigenfunction of eigenvalue one.

Over the edge $x\sim xa$ of $Z$, the forward matchings alone support
the doubly stochastic operator required in~\eqref{eq:norm}.
Theorem~\ref{thm:round} and Proposition~\ref{prop:rigid} give the integer and fractional costs and
list feasibility over $Z$. The homomorphic section transfers these conclusions to $P$. This proves~\eqref{eq:main} with
$\eta=1-\max\{\theta,\epsilon\}$.
Proposition~\ref{prop:rigid} and the twin description identify all
maximum independent sets with those of $P$. More generally, divide
each positive weight first among its twins and then among their
preimages. A maximum-weight set in $Z$ uses all or none of each twin
class. Proposition~\ref{prop:rigid} thus gives the weight assertion
for the composite. Both projections have equal fibers, so the
incidence count in Corollary~\ref{cor:tight} applies as well. This proves the additional statements
when $P=X$.
\end{proof}

\subsection{A prescribed connected base without transitivity}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:over}]
Write $d_i=\deg_X(i)>0$. Replace vertex $i$ by $d_i$ independent twins.
Let $L$ be a common multiple of the integers $d_i d_j$ for $ij\in E(X)$.
Between each pair of twins over $ij$ put $L/(d_i d_j)$ parallel edges.
The resulting multigraph $Q$ is $L$-regular, since each of the $d_i$
neighbors contributes $L/d_i$ to the degree of a twin over $i$.
It is connected and nonbipartite. Its underlying simple graph $G$
projects onto $X$ with a homomorphic section.

Use~\eqref{eq:lps} with $\epsilon=1/(3\Delta(G)^{3/2})$. Orient each
edge of $Q$ once and index the translations in Lemma~\ref{lem:translate}
by these edges, distinguishing parallel copies. Replace every vertex
of $Q$ by a fiber $\Gamma_\ell$. For an oriented edge $e:u\to v$ join
$(u,x)$ to $(v,xU_e s V_e)$ for each $s\in S$ and $x\in\Gamma_\ell$.
Reverse traversal uses the inverse matching. A repeated edge between
the same lifted vertices would give a reduced relation of length two.
Consecutive formal inverses would immediately retrace a matching.
The graph is therefore simple, $L(p+1)$-regular and of girth at least
$\gamma'\log\ell$, again at least $(\gamma'/4)\log|V(Y)|$ for large $\ell$.

On fiber constants the operator is $T_Q$, with parallel edges counted.
It has norm less than one off constants. For a function centered on
each fiber, let $a_u$ be its norm on fiber $u$. By the triangle
inequality the corresponding output norm is at most
$\epsilon (T_Q a)_u$. Squaring and averaging over $u$, and using
$\|T_Q\|\le1$, proves the required uniform bound and connectivity.
One block of matchings per adjacent pair gives~\eqref{eq:norm}
over $G$. Apply Theorem~\ref{thm:round} and
Proposition~\ref{prop:rigid} there and use the section of $G\to X$.
The final fibers over $i$ have size $d_i|\Gamma_\ell|$.
Splitting the weight at $i$ among its $d_i$ twins and then uniformly
within each fiber gives exactly the weights in Theorem~\ref{thm:over}.
Positivity again forces maximum-weight sets to take all twins of
every vertex they meet.
\end{proof}

\begin{example}[What can fail for a nontransitive base]\label{ex:leaf}
Attach a pendant vertex $x$ to vertex $a$ of a triangle $abc$.
Here $\chi_1(X)=\chi_f(X)=3$. In the preceding construction the
fibers have sizes proportional to $(3,2,2,1)$ in order $a,b,c,x$.
The sets $\{a\}$ and $\{b,x\}$ both maximize the sum of degrees.
Thus the fiber over $a$ alone is a maximum independent set of $Y$,
although $\{a\}$ is not maximum by cardinality in $X$. This explains
why Theorem~\ref{thm:over} divides weights by fiber size.

Give the three triangle fibers three different colors. Each vertex
over $x$ may independently take the color of $b$ or of $c$. Using
both choices on that fiber gives a tight coloring of $Y$ which cannot
be the pullback of a coloring of $X$.
\end{example}

\begin{remark}[The spectral bound over a prescribed base]\label{rem:norm}
In either construction of Theorem~\ref{thm:over}, the largest absolute
nontrivial normalized eigenvalue of $Y$ equals that of $X$. For
irregular $X$ use its simple random walk, or equivalently the
symmetric normalized adjacency $D_X^{-1/2}A_XD_X^{-1/2}$, with $D_X$
the degree matrix and $A_X$ the adjacency matrix. Indeed, on functions
constant on twin classes, the walk on $Q$ gives probability $1/d_i$
to each original neighbor of $i$, and it annihilates functions summing
to zero within each twin class. The same description applies to $Z$
when $P=X$. These eigenvalues survive on fiber constants.

Write $\Delta=\Delta(X)$. On an edge $ij$ the Rayleigh quotient
of $e_i-e_j$ for the symmetric matrix is $-1/\sqrt{d_i d_j}$.
The least eigenvalue is therefore at most $-1/\Delta$.
The extra eigenvalues on centered fibers have absolute value at most
$1/(3\Delta^{3/2})<1/\Delta$, since the simple twin graph has
maximum degree at least $\Delta$. Thus they do not increase the
largest absolute nontrivial eigenvalue.
\end{remark}

\section{Prescribing the tight multiplicities}\label{sec:prescribe}

For a nonempty graph $G$ set $\chi_0(G)=0$ and define
\[
               E(G)=\{b\in\Z_{\ge0}:\chi_b(G)=b\chi_f(G)\}.
\]
Concatenating disjoint palettes proves closure under addition.
Rational optimality supplies a positive member. We now specify this
set, the fractional chromatic number and the ordinary chromatic number
at the same time.

Let $\lambda>2$ be rational and let $E\subseteq\Z_{\ge0}$ contain zero
and a positive element, be closed under addition, and satisfy
$\lambda E\subseteq\Z$. Write $m$ for its least positive member and
$\mathcal A$ for its positive members which are not sums of two positive
members. This set generates $E$ by induction. It is finite: apart from
$m$, each member must be the smallest in its residue class modulo $m$.
Put
\[
    p_E(b)=\begin{cases}
       \lambda b & b\in E,\\
       \lfloor\lambda b\rfloor+1 & b\notin E .
    \end{cases}
\]

\begin{theorem}[Exact multiplicities and counts]\label{thm:exact}
The data $\chi_f(G)=\lambda$, $E(G)=E$, $\chi_1(G)=c$ are realizable
by a finite graph precisely for the integers
\begin{equation}\label{eq:interval}
                       p_E(1)\le c\le 2+(\lambda-2)m.
\end{equation}
For every such choice there is a family of Cayley expanders as in
Theorem~\ref{thm:main} attaining the smallest possible costs
simultaneously at all positive multiplicities:
\begin{equation}\label{eq:least}
               \chi_b=\max\{p_E(b),\ c+2(b-1)\}.
\end{equation}
For this family the number $N_b$ of tight $b$-fold colorings up to
permuting colors satisfies
\begin{equation}\label{eq:count}
            \sum_{b\ge0}N_b z^b=\prod_{a\in\mathcal A}(1-z^a)^{-1},
                    \qquad N_0=1 .
\end{equation}
There is also a family attaining the greatest possible costs
simultaneously. Its sequence is that of
$K_c\times\prod_{a\in\mathcal A}\KG(\lambda a,a)$.
The family realizing this greatest sequence may also be chosen to
satisfy~\eqref{eq:count}.
\end{theorem}

\subsection{Colorings at equality in a Kneser product}

The independence ratio of a Kneser product is classical
\cite{frankl84,zhang}. The two numerical identities below are known:
see Zhu~\cite{fzhu} for fractional chromatic numbers of direct
products and Hajiabolhassan and Meunier~\cite{hm} for the ordinary
chromatic number of Kneser products. We include the arguments because
the enumeration needs the equality cases and the multiplicity of each
star, even when several factors are identical.

\begin{lemma}\label{lem:stars}
Let $P=\prod_{i=1}^s\KG(n_i,k_i)$ with $s\ge1$ and $n_i>2k_i>0$.
Then
\[
          \chi_f(P)=\rho:=\min_i n_i/k_i,\qquad
          \chi_1(P)=\min_i (n_i-2k_i+2).
\]
Tight $b$-fold colorings, up to permuting colors, correspond bijectively
to the solutions
\[
               b=\sum_{i:n_i/k_i=\rho} k_i t_i,\qquad
               t_i\in\Z_{\ge0}.
\]
In coordinate $i$ each of its $n_i$ stars occurs $t_i$ times, a star
being the family of tuples whose $i$th set contains a given element.
\end{lemma}
\begin{proof}
On $\KG(n,k)$ write $u_S(X)=\one_{\{S\subseteq X\}}$ for $|S|=j\le k$.
Their spans $U_j$ are nested, since for $|R|=j-1$ one has
$\sum_{a\notin R} u_{R\cup\{a\}}=(k-j+1)u_R$. The last span is the whole function space. The
normalized adjacency satisfies
\[
          T u_S=\frac{\binom{k}{j}}{\binom{n-k}{j}}
                     \sum_{R\subseteq S}(-1)^{|R|}u_R .
\]
Indeed the neighbor must contain $S$ and be disjoint from $X$.
Modulo $U_{j-1}$ only the term $R=S$ remains. By self-adjointness,
$U_j\cap U_{j-1}^\perp$ is invariant, and its eigenvalue is
$(-1)^j\binom{k}{j}/\binom{n-k}{j}$. Absolute values decrease strictly
with $j$. In the tensor product the least eigenvalue is
$-1/(\rho-1)$, attained only by one first-level factor with
$n_i/k_i=\rho$ and constants elsewhere. Its eigenspace consists of
sums of centered linear functions of membership indicators in those
coordinates.

For the indicator $w$ of an independent set of density $s'$,
\[
         0=\langle w,T_P w\rangle
              \ge (s')^2-\frac{s'-(s')^2}{\rho-1}.
\]
Thus $s'\le1/\rho$, attained by a star in any minimizing coordinate.
At equality $w-s'\one$ is in the least eigenspace. Two nonconstant
summands depending on separate coordinates would give at least three
values. In the one remaining coordinate, swapping two elements shows
that all differences of coefficients of the affine Boolean function
lie in $\{-1,0,1\}$. Subtract the smallest coefficient from all
coefficients, absorbing the shift into the constant. The function is
now a constant plus $|X\cap S|$ for a nonempty proper $S$. For $k\ge2$
the range from $\max(0,k+|S|-n)$ to $\min(k,|S|)$ contains at least
three integers unless $S$ or its complement is a singleton. A star
complement has density greater than $1/2$. For $k=1$, density $1/n$
in this factor already specifies one singleton. Hence the maximum sets
are exactly the stated stars.

Counting incidences gives the fractional lower bound $\rho$, attained
by weighting all stars in one minimizing coordinate $i$ by $1/k_i$.
At tightness all color classes must be maximum. Every vertex has
exactly $b$ colors. Comparing two tuples differing by one exchange
forces equal multiplicities for all stars in that coordinate.
Conversely the indicated repetitions yield a tight coloring.

For the ordinary chromatic number use Lov\'asz's theorem
$\chi_1(\KG(n,k))=n-2k+2$ \cite{lovasz84} and the reduction of Stahl
\cite{stahl83}. For $k\ge2$, a homomorphism
$\KG(n,k)\to\KG(n-2,k-1)$ deletes the last two ground elements.
A set containing exactly one keeps its remaining elements. A set
containing neither drops its least element. A set containing both adds
the least element of $[n-2]$ missing from the set. In the last case a
disjoint partner contains neither and drops the added element if
present, since every smaller element belongs to the first set.
This proves disjointness. Set $r=\max_i k_i$ and $c_0=\min_i(n_i-2k_i+2)$.
Repeated reduction and ground-set inclusion map
$\KG(2r+c_0-2,r)$ to every factor and hence to $P$. This gives the
lower bound $c_0$. Projection gives the upper bound.
\end{proof}

\subsection{The two extremal sequences}

\begin{proof}[Proof of Theorem~\ref{thm:exact}]
The reduction just proved yields $\chi_b(G)\ge c+2(b-1)$ by starting
from a homomorphism to $\KG(\chi_b(G),b)$. At $b=m$ this gives the
upper endpoint in~\eqref{eq:interval}. Integrality and the equality
set imply $\chi_b(G)\ge p_E(b)$. This proves necessity and the lower
bound in~\eqref{eq:least}.

\smallskip\noindent\emph{Greatest sequence.}
Every graph with these data maps to
$K_c\times\prod_{a\in\mathcal A}\KG(\lambda a,a)$ by its colorings at
$1$ and at the generators. Its costs are therefore bounded above by
those of the product. By Lemma~\ref{lem:stars} the product has ordinary
chromatic number $c$, since $2+(\lambda-2)a\ge c$ for every generator.
Its fractional chromatic number is $\lambda$. When $c>\lambda$,
only the factors indexed by $\mathcal A$ have minimizing ratio. When
$c=\lambda$, necessarily $1\in E$, so $\mathcal A=\{1\}$ and the
product contains $K_c$ twice. Remove one copy in this case. Projection
and the diagonal map preserve the sequence in both directions.
Now every minimizing factor occurs once. The lemma gives the required
equality set and~\eqref{eq:count}.

\smallskip\noindent\emph{Least sequence.}
Write $h(b)$ for the right side of~\eqref{eq:least} and $h(0)=0$.
For $b\ge m$ one has $c+2(b-1)\le\lambda b$, so $h(b)=p_E(b)$.
In particular $h(b)=\lambda b$ exactly on $E$. Use the explicit set
\begin{equation}\label{eq:finite}
          J=\mathcal A\ \cup\ \bigl(\{1,\ldots,2m-1\}\setminus E\bigr),
          \qquad P=\prod_{j\in J}\KG(h(j),j).
\end{equation}
The set $J$ contains $1$, even for $m=1$, and has at most $2m-2$
indices outside $\mathcal A$ since $m\in E$. Each factor has $h(j)>2j$.
The formula of Lemma~\ref{lem:stars} gives $\chi_1(P)=c$, since
$h(j)-2j+2\ge c$ with equality at $1$. The minimizing factors have
indices precisely in $\mathcal A$, each once. Thus $\chi_f(P)=\lambda$,
$E(P)=E$ and the count is~\eqref{eq:count}.

It remains to realize $h(b)$ colors at every multiplicity. For $b\in E$,
concatenate projections according to a decomposition into generators.
For $b\notin E$ below $2m$, use the projection indexed by $b$.
Otherwise $b\ge2m$ and $b-m\notin E$ by closure under addition.
Since $b-m\ge m$ and $\lambda m$ is integral,
\[
      h(b)=\lfloor\lambda b\rfloor+1
           =\lambda m+\lfloor\lambda(b-m)\rfloor+1=h(m)+h(b-m).
\]
Use induction with disjoint palettes. This attains the necessary lower
bound simultaneously for all $b$.

Both products are connected and vertex-transitive, by the walk
argument of Lemma~\ref{lem:prod} and nonbipartiteness of each factor.
Apply Theorem~\ref{thm:over}. Pullback commutes with permuting colors,
so both families retain their counts.
\end{proof}

\begin{remark}[Equal costs can have different counts]\label{rem:repeat}
In either product just constructed, replace each minimizing factor
indexed by $a$ by $q_a\ge1$ copies. Projection and diagonal maps
preserve every $\chi_b$. The independent variables for the different
coordinates in Lemma~\ref{lem:stars} change the counting series to
$\prod_{a\in\mathcal A}(1-z^a)^{-q_a}$. This also holds on the
corresponding Cayley expanders by Theorem~\ref{thm:over}.
For instance, $K_3$ and $K_3\times K_3$ both have $\chi_b=3b$, but
have respectively $1$ and $b+1$ tight colorings up to color permutation.
\end{remark}

\needspace{11\baselineskip}
\begin{example}[Nine exceptions and two tight colorings]\label{ex:nine}
Set $\lambda=3$, $E=\{4u+7v:u,v\in\Z_{\ge0}\}$ and $c=4$.
The least members in residues $0,1,2,3$ modulo four are $0,21,14,7$.
The missing positive integers are exactly the nine listed in
Section~\ref{sec:intro}. For the least sequence one can use just
\[
       \KG(12,4)\times\KG(21,7)\times K_4
                     \times\KG(7,2)\times\KG(10,3).
\]
Here $h(b)=p_E(b)$ even below $m$. On $E$ use the first two projections. Off $E$ write $b=4u+r$ with
$1\le r\le3$ and use $u$ copies of the first and the projection
corresponding to $r$. At $b=28$ there are exactly two tight colorings
up to renaming the $84$ colors. They come from $(u,v)=(7,0),(0,4)$.
No additional tight coloring appears in any of the
Cayley graphs. For comparison, $E=2\Z_{\ge0}$ with the same $\lambda$
and $c$ gives the least cost $3b+1$ for every odd $b$ and $3b$ for
every even $b$. The two families agree at $b=1$ and in fractional
chromatic number but differ already at $b=2$.
\end{example}

\section{Scope and verification}
The degree and expansion constants depend on the input. The
transitive group can give a large degree. Neither degree optimality
nor efficient computation of the sequence is asserted. The
probabilistic choice of translations can be replaced by a finite
search checking all short words at the chosen prime.

The source includes a Python program after the document. Extract lines
starting with \texttt{\%Q08}, remove the prefix and following space,
and run with Python 3.9 or later, with assertions enabled. Only the
standard library is required. The checks cover greedy recovery on
density tables and actual colorings, including a lift of $K_4$ with
$255$ vertices per fiber. They test~\eqref{eq:dom} and compare
\eqref{eq:leading} with interpolation for two blocks over $\FF_{1009}$
through word length four, including a projective involution. They
also count colorings directly on small products through $b=8$ and test
the arithmetic of~\eqref{eq:finite} through $b=90$. The proofs above
apply to all multiplicities independently of these finite checks.

\clearpage
\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.


\begingroup
\small\raggedright

\endgroup

\begin{thebibliography}{99}
\bibitem{stahl83} S. Stahl, $n$-Tuple colorings and associated graphs, \emph{J. Combin. Theory Ser. B} 20 (1976), 185--203, \href{https://doi.org/10.1016/0095-8956(76)90010-1}{doi:10.1016/0095-8956(76)90010-1}.
\bibitem{vhx84} J. van den Heuvel and X. Xu, Multi-colouring of Kneser graphs: notes on Stahl's conjecture, \href{https://arxiv.org/abs/2407.05730}{arXiv:2407.05730}.
\bibitem{nz84} J. Ne\v{s}et\v{r}il and X. Zhu, On sparse graphs with given colorings and homomorphisms, \emph{J. Combin. Theory Ser. B} 90 (2004), 161--172, \href{https://doi.org/10.1016/j.jctb.2003.06.001}{doi:10.1016/j.jctb.2003.06.001}.
\bibitem{kun} G. Kun, Constraints, MMSNP and expander relational structures, \href{https://arxiv.org/abs/0706.1701}{arXiv:0706.1701v2} (2013), Lemma~13.
\bibitem{lps84} A. Lubotzky, R. Phillips and P. Sarnak, Ramanujan graphs, \emph{Combinatorica} 8 (1988), 261--277, \href{https://doi.org/10.1007/BF02126799}{doi:10.1007/BF02126799}.
\bibitem{an84} N. Alon and R. Nenadov, Optimal induced universal graphs for bounded-degree graphs, \href{https://arxiv.org/abs/1607.03234}{arXiv:1607.03234}, Theorem 3.1.
\bibitem{book} G. Davidoff, P. Sarnak and A. Valette, \emph{Elementary Number Theory, Group Theory and Ramanujan Graphs}, London Math. Soc. Student Texts 55, Cambridge University Press, 2003, \href{https://doi.org/10.1017/CBO9780511615825}{doi:10.1017/CBO9780511615825}.
\bibitem{random} A. Gamburd, S. Hoory, M. Shahshahani, A. Shalev and B. Vir\'ag, On the girth of random Cayley graphs, \emph{Random Structures Algorithms} 35 (2009), 100--117, \href{https://doi.org/10.1002/rsa.20266}{doi:10.1002/rsa.20266}.
\bibitem{mixed} H. Bradford, J. Schneider and A. Thom, The length of mixed identities for finite groups, \emph{J. Algebra} 670 (2025), 13--47, \href{https://doi.org/10.1016/j.jalgebra.2025.02.014}{doi:10.1016/j.jalgebra.2025.02.014}.
\bibitem{sab} G. Sabidussi, Vertex-transitive graphs, \emph{Monatsh. Math.} 68 (1964), 426--438, \href{https://doi.org/10.1007/BF01304186}{doi:10.1007/BF01304186}.
\bibitem{frankl84} P. Frankl, An Erd\H{o}s--Ko--Rado theorem for direct products, \emph{European J. Combin.} 17 (1996), 727--730, \href{https://doi.org/10.1006/eujc.1996.0063}{doi:10.1006/eujc.1996.0063}.
\bibitem{zhang} H. Zhang, Independent sets in direct products of vertex-transitive graphs, \href{https://arxiv.org/abs/1007.0797}{arXiv:1007.0797} (2010).
\bibitem{fzhu} X. Zhu, The fractional version of Hedetniemi's conjecture is true, \emph{European J. Combin.} 32 (2011), 1168--1175, \href{https://doi.org/10.1016/j.ejc.2011.03.004}{doi:10.1016/j.ejc.2011.03.004}.
\bibitem{hm} H. Hajiabolhassan and F. Meunier, Hedetniemi's conjecture for Kneser hypergraphs, \emph{J. Combin. Theory Ser. A} 143 (2016), 42--55, \href{https://doi.org/10.1016/j.jcta.2016.05.002}{doi:10.1016/j.jcta.2016.05.002}.
\bibitem{lovasz84} L. Lov\'asz, Kneser's conjecture, chromatic number, and homotopy, \emph{J. Combin. Theory Ser. A} 25 (1978), 319--324, \href{https://doi.org/10.1016/0097-3165(78)90022-5}{doi:10.1016/0097-3165(78)90022-5}.
\end{thebibliography}
\end{document}